\documentclass[11pt,letterpaper]{amsart}
\usepackage[letterpaper,margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,pdftitle={Every separable non-Hilbertian Banach space is ergodic},pdfauthor={Ian D'Ambrosio}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\K}{\mathbb K}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\id}{Id}
\DeclareMathOperator{\Sub}{Sub}
\DeclareMathOperator{\ran}{ran}
\title[Ergodicity of non-Hilbertian spaces]{Every separable non-Hilbertian Banach space is ergodic}
\author[Ian D'Ambrosio]{Ian D'Ambrosio\\ Nth Research Collective}
\date{December 26, 2026}
\begin{document}
\begin{abstract}
We prove the Ferenczi--Rosendal conjecture on ergodic Banach spaces, stated as Conjecture 1.9 by Cuellar Carrera, de Rancourt and Ferenczi in 2023.
In every separable non-Hilbertian Banach space, eventual equality of binary sequences Borel reduces to isomorphism of infinite-dimensional closed subspaces.
In particular there are continuum many subspace types.
We construct finite-dimensional spaces on which every rank-one expansion of the cell identities has large unconditional constant.
Yet each subspace of prescribed small dimension in a sum of late stages lies almost inside a space with an unconditional basis of constant two.
This distinction separates the codes even under isomorphisms that mix all the stages.
\end{abstract}
\maketitle

\section{The problem and the construction}
Fix $\K=\R$ or $\C$. Isomorphisms are bounded linear bijections with bounded inverses over this field. A space is Hilbertian if it is isomorphic to a Hilbert space.
For a separable Banach space $X$, let $\Sub(X)$ consist of its infinite-dimensional closed linear subspaces. Equip it with the Effros Borel structure generated by the sets of subspaces meeting an open set. On Cantor space $2^{\N}$ write $a\,E_0\,b$ when $a_l=b_l$ for all sufficiently large $l$.

\begin{theorem}\label{main}
For every separable infinite-dimensional non-Hilbertian Banach space $X$ there is a Borel map $\Phi:2^{\N}\to\Sub(X)$ such that for all $a,b$,
\[
                 \Phi(a)\simeq\Phi(b)\quad\Longleftrightarrow\quad a\,E_0\,b.
\]
\end{theorem}

This is ergodicity in the sense of Ferenczi and Rosendal \cite{FR}. It settles \cite[Conjecture 1.9]{CDF}. Repeating each bit on its own infinite part of a partition of $\N$ gives continuum many distinct types. There are at most continuum many closed sets, since the basic open sets they meet determine them. The separable infinite-dimensional Hilbert space has only one such type. This answers Godefroy's counting question and excludes exactly two types, as asked by Johnson \cite[Questions 1.1 and 1.2]{CDF}.

Anisca obtained ergodicity in the asymptotically Hilbertian case for non-Hilbertian spaces \cite{AE}. Cuellar Carrera \cite{CC} obtained it outside the near-Hilbert class. More recently de Rancourt and Kurka \cite{RK} treated, among others, the Kalton--Peck space.

Hamad's manuscript \cite{H} claims that finitely many types force Hilbertianity. In particular, Hamad already claims the negative answer to Johnson's question. The advance here is from infinitely many types to continuum many, and more precisely to a Borel reduction of $E_0$ in every separable non-Hilbertian space. The finiteness argument alone leaves open a countably infinite list.

We follow Hamad's preliminary reductions, spectral argument, lattice estimates, construction of diffuse families, removal of column permutations and tests on slices of a product. We prove the arguments used here without assuming his results. Anisca's work on unconditional decompositions \cite{AU} and Hamad's use of block dimensions motivate the distinction between a whole stage and its small subspaces.

\subsection*{How to remember infinitely many choices}
An unbounded integer invariant can distinguish infinitely many spaces without excluding a countable list. Instead we arrange that the presence of a particular finite-dimensional summand can be detected against the combined effect of all earlier and later choices.

For example, consider two codes beginning $101$ and $110$. At position three the first uses a space $F_3$ and the second uses a basis interval of the same dimension. This alone cannot distinguish them: changing finitely many bits must preserve isomorphism. But suppose that this discrepancy recurs at arbitrarily late positions $l$. An isomorphism and its inverse then factor the identity of $F_l$ through a space missing that summand. The earlier positions cost at most a constant times their total dimension. We make the cost of $F_l$ much larger. The later positions could have even larger cost, but the image of $F_l$ sees only a small subspace of their sum. On such subspaces the cost is bounded.

The two estimates come from the same coordinates. In each column we observe many scalar products $u_r^*x$, add free variables $y_r$, and keep small copies of $x$ and $y$. Each observation row has its own norm across columns. On a small subspace only a few observations matter in any one column. There we can use $u_r^*x+y_r$ in place of $y_r$. On a whole column, a trace estimate forces any rank-one expansion to send some input invisible to a row into plain view in that row. We need a family of norms that can amplify this error \emph{after} the row has been chosen in every column.

Section~\ref{reduction} gives the geometric setting. Sections~\ref{array} and~\ref{coding} prove the two cost estimates and the reduction from the required families of norms. Section~\ref{copies} constructs the families if a comparison after column permutations fails. Otherwise we build them on products in Section~\ref{product}. Section~\ref{gauss} proves the embedding needed for that construction.

\section{Reduction to an unconditional basis}\label{reduction}
We follow the preliminary reductions of \cite[Section 1]{H}, postponing the use of type and cotype until after the spectral argument.
For a finite-dimensional space $G$ let $d_2(G)$ be its Banach--Mazur distance to Euclidean space, the infimum of $\|T\|\|T^{-1}\|$ over such isomorphisms. A space is Hilbertian precisely when these distances on its finite-dimensional subspaces are bounded. Indeed scale the Euclidean norms to dominate the given norm, with a common upper comparison. Take an ultralimit of the inner products along an ultrafilter on finite-dimensional subspaces containing every final segment under inclusion. Each finite list of vectors lies in the subspaces on such a segment, so all inner product identities and both bounds pass to the limit.

Call a non-Hilbertian space $d_2$-minimal if it embeds isomorphically into each of its non-Hilbertian closed subspaces. Suppose that Theorem~\ref{main} fails. Non-ergodicity passes to closed subspaces: the inclusion of their spaces of subspaces is Borel by the open-set definition. We use two results of Cuellar Carrera, de Rancourt and Ferenczi, with the journal numbering. The authors state on p.~3537 of \cite{CDF} that their results transpose to the complex case. We use this statement for their own results only.
\begin{enumerate}
\item By \cite[Theorem 1.33]{CDF} the counterexample contains a $d_2$-minimal subspace which either has an unconditional basis or contains no topological direct sum of two non-Hilbertian subspaces.
\item By \cite[Proposition 5.20(2), Example 3.17]{CDF} a $d_2$-minimal space embeds into all its non-Hilbertian subspaces with a common distortion bound.
\end{enumerate}
These assertions concern the fixed scalar field. Minimality persists under equivalent norms, with a possible change of the uniform bound. Each non-Hilbertian subspace inherits uniform minimality by restriction of the embeddings.

\subsection{Two approximate kernels}
We first exclude the second alternative without any assumption on type. We include the finite Euclidean section argument to specify the field throughout.

\begin{lemma}\label{euclidean}
Every infinite-dimensional Banach space contains, for each $k$, the image of a linear map $B$ on $\K^k$ with $|v|\le\|Bv\|\le2|v|$. Here and below $|\cdot|$ denotes Euclidean length.
\end{lemma}
\begin{proof}
On an $N$-dimensional subspace use coordinates maximizing the absolute determinant of a map taking the Euclidean ball into the norm ball. Compactness gives a maximum, positive by scaling. In these coordinates $\|x\|\le |x|$ and the identity maximizes the determinant modulus.

Identify functionals with Euclidean vectors. For each subspace $E$ of dimension below $N/2$, some dual unit vector has distance at least $1/\sqrt2$ from $E$. Otherwise the maximum distance $a$ is smaller. Dilate $E$ by $1-t$ and $E^\perp$ by $1+t$. Under the adjoint each dual unit vector has squared length at most $(1-t)^2+4ta^2<1$ for small positive $t$. The map is admissible by duality but has determinant greater than one. Thus we can choose $\lfloor N/2\rfloor$ dual unit vectors each at distance at least $1/\sqrt2$ from the span of its predecessors.

Let $g$ be standard Gaussian, with independent standard real and imaginary parts in the complex case. Condition on the orthogonal projection onto the preceding span. The real part of the next functional on $g$ has conditional variance at least $1/2$. For fixed $R$, its conditional probability of lying in $[-R,R]$ is at most $p_R<1$, uniformly in the mean. Indeed the centered interval maximizes the mass for a symmetric decreasing density. Thus $\Pr(\|g\|\le R)\le p_R^{\lfloor N/2\rfloor}$ and $M=\E\|g\|\to\infty$.

For later use, every $L$-Lipschitz function $F$ on real Euclidean space satisfies
\begin{equation}\label{dev}
                  \E|F(g)-\E F(g)|\le 2L.
\end{equation}
Compare with an independent copy $h$ by Jensen's inequality. For smooth $F$ integrate the derivative along $g\cos t+h\sin t$, $0\le t\le\pi/2$. The velocity is a standard Gaussian independent of the point. Thus the mean absolute derivative is at most $L$. Convolution with smooth probability densities supported on balls shrinking to zero gives the general case.

Take independent copies of $g$ as columns of $A$. For each unit $v\in\K^k$, $Av$ has the law of $g$. On a fixed finite $1/16$-net of that sphere, \eqref{dev} and Markov's inequality give a realization with all $\|Av\|/M$ in $[7/8,9/8]$ for large $N$. Approximation by the net gives $\|A/M\|\le(9/8)/(1-1/16)=6/5$, then a lower bound $7/8-(6/5)/16=4/5$. Rescale.
\end{proof}

\begin{proposition}\label{split}
A $d_2$-minimal space contains a topological direct sum of two non-Hilbertian closed subspaces.
\end{proposition}
\begin{proof}
We follow Hamad \cite[Section 2]{H}. We shall find two coprime polynomials in one operator, each small on a non-Hilbertian subspace. The difficulty is to retain large Euclidean distance on the approximate kernels. In the real case we pass to real polynomials before constructing those kernels.

Choose finite-dimensional blocks $F_i$ with $d_2(F_i)\to\infty$. After each choice put future blocks in the kernels of finitely many unit functionals whose maximum modulus dominates half the norm on the span so far. Compactness gives the functionals. Every finite-codimensional subspace is still non-Hilbertian since it has a finite-dimensional complement. The initial projections on the closed span $F$ have norm at most two. The even span is non-Hilbertian. By minimality there is an operator $T:F\to F$ into that span bounded below by $c>0$. The projections onto $G_j=F_{2j-1}$ have norm at most four and kill $T$.

For a map $A$ on a finite-dimensional domain let $\gamma(A)$ be the infimum of products of factor norms through finite-dimensional Hilbert spaces. It dominates operator norm. Balancing each pair of factor norms and taking a Hilbert sum proves the triangle inequality. Composition costs at most the norm of the added map. Restricting the intermediate space to the image of the first factor permits replacing the codomain by $\ran A$ without changing $\gamma$. Hence $\gamma(LA)\ge b\gamma(A)$ if $L$ is bounded below by $b$ there, by applying the inverse on the range. For an inclusion of $G$ the factorization norm is exactly $d_2(G)$.

Work first over $\C$, complexifying real spaces with norm $\sup_\theta\|\Re(e^{i\theta}x)\|$. This preserves the operator bounds above and below. Put $D_j=d_2(G_j)$ over $\C$. These distances still diverge by restriction to real vectors. For complex polynomials set
\[
             \nu(P)=\limsup_j D_j^{-1}\gamma(P(T)|_{G_j}).
\]
This is a finite seminorm with $\nu(1)=1$. For $P=a+zR$, odd projection and the lower bound on $T$ give
\[
       |a|\le4\nu(P),\qquad c\nu(R)\le\nu(P-a)\le5\nu(P).
\]
Thus coefficient $n$ is bounded in modulus by $4(5/c)^n\nu(P)$. This proves definiteness and continuity of evaluation for $|z|<c/5$. Multiplication by $z$ extends to an operator $S$ of norm at most $\|T\|$ on the completion. Its spectrum contains that disk since evaluation annihilates the corresponding shifted range.

Take the outermost spectral point on each of two distinct rays in the open upper half-plane. For either point $\lambda$, invertible shifts approach $S-\lambda$ along the ray. Their inverse norms diverge, by the Neumann series bound for the distance to noninvertibility. Normalize inverse images of nearly norming unit vectors and approximate by polynomials. Thus for any $\eta>0$ one can achieve
\[
                    \nu(P)=1,\qquad \nu((z-\lambda)P)<\eta.
\]
In the original field put $q=z-\lambda$ over $\C$ and $q=(z-\lambda)(z-\bar\lambda)$ over $\R$. Write $L=q(T)$. For every finite-codimensional closed $Y\subset F$ and every $h>0$ we claim that maps $A$ into $Y$ exist with
\begin{equation}\label{ratio}
        \gamma(LA)\le h\gamma(A),\qquad \gamma(A)/\|A\|\text{ arbitrarily large}.
\end{equation}
Project $P(T)$ onto $Y$ along a fixed finite-dimensional complement, complexifying this projection if necessary. The normalized limsups before and after $L$ do not change. For fixed $P$ the discarded maps factor at bounded cost through the complement. Since $\nu(qP)\le (1+\|T\|+|\lambda|)\eta$, arbitrarily late restrictions of the projected operator to $G_j$ have cost at least $D_j/2$ and cost after $L$ at most $2(1+\|T\|+|\lambda|)\eta D_j$. Their operator norms stay bounded for fixed $P$.

Over $\R$ restrict to the real block and take the real or imaginary part with larger real factorization norm. Each part after $L$ has real cost at most the complex bound, by restriction and projection. Conversely a real Hilbert factorization complexifies at cost at most twice its original cost: the complexification norm on the Hilbert space lies between $1/\sqrt2$ and one times its Hermitian norm. The complex operator is the sum of the two complexified parts with coefficients $1,i$. Thus the larger real cost before $L$ is at least $D_j/8$. Choose $\eta$ small first, then $j$ large. This proves \eqref{ratio}.

In particular $L$ is bounded below on no finite-codimensional subspace. Inside any such subspace we can find an infinite-dimensional closed span on which $L$ has norm at most $\eps$, for any $\eps>0$. Use the finite norming constraints above to choose unit vectors with image norms at most $\eps 2^{-i}/4$, $i\ge1$. Their coordinate projections cost at most four.

Choose $A$ as in \eqref{ratio} and factor $LA=VH$ through Euclidean space with $\|V\|\le1$ and $\|H\|\le2h\gamma(A)$. Inside $Y$ impose also the kernels of a finite half-norming set for $\ran A$. In the resulting space use the preceding paragraph and Lemma~\ref{euclidean} to obtain $B$ on this Euclidean space with $\|LBv\|\le\eps\|Bv\|$. Set $J=A+\eps^{-1}BH$. The norming constraints and the triangle inequality give
\[
 \|Ax\|\le2\|Jx\|,\quad \|Hx\|\le\|BHx\|\le3\eps\|Jx\|,\quad
 \|LJx\|\le6\eps\|Jx\|.
\]
Since $Jx\mapsto Ax$ has norm at most two,
\[
 \gamma(A)\le2d_2(\ran J)\|J\|\le 2d_2(\ran J)(\|A\|+4h\gamma(A)/\eps).
\]
For fixed $\eps$ we can force arbitrarily large distance by first decreasing $h$, then increasing the ratio in \eqref{ratio}.

Concatenate such ranges with distances tending to infinity, again using finite norming constraints. The block projections cost at most four. Taking the sum of the positive $\eps$'s sufficiently small makes $L$ arbitrarily small on this non-Hilbertian closed span. The two polynomials have disjoint root sets. Write $b_1q_1+b_2q_2=1$ over the original field. For $D=b_1(T)q_1(T)$ arrange $\|D\|\le1/4$ on the first span and $\|\id-D\|\le1/4$ on the second. For $x,y$ in these respective spans apply both operators to $x+y$. This yields
\[
 (\|D\|+\|\id-D\|)\|x+y\|\ge(\|x\|+\|y\|)/2,
\]
as required.
\end{proof}

We now write $X$ for the non-ergodic $d_2$-minimal subspace with an unconditional basis. Renorm by the supremum over all coordinate multipliers of modulus at most one and normalize the basis. Unconditionality makes this an equivalent norm. Throughout the paper unconditional constants use these multipliers, also over $\C$.

Every fixed finite power of $X$ embeds in $X$ by the coordinate partition argument of \cite[Section 1]{H}. Indeed every tail has finite-dimensional subspaces of unbounded Euclidean distance. Finite truncation on each such space costs arbitrarily little distortion by compactness. Distribute successive intervals of increasing distances cyclically among the required sets. Embed $X$ in each of their spans by minimality and add the embeddings. Contractive projections give the lower bound for the maximum sum, and the triangle inequality gives the upper bound.

\subsection{The scalar field in the type and cotype estimates}
We need Cuellar Carrera's near-Hilbert theorem only now. We give the transfer to complex spaces with an unconditional basis because real non-isomorphism alone need not distinguish complexifications.

\begin{lemma}\label{type}
The space $X$ has type $p$ and cotype $s$ for all $1<p<2<s<\infty$. Thus for independent symmetric signs $\eps_i$,
\[
 C_s^{-1}\Big(\sum_i\|x_i\|^s\Big)^{1/s}
 \le\Big(\E\big\|\sum_i\eps_i x_i\big\|^2\Big)^{1/2}
 \le T_p\Big(\sum_i\|x_i\|^p\Big)^{1/p}.
\]
\end{lemma}
\begin{proof}
Let $R$ be the closed real span of the basis. In the complex case coordinate conjugation is isometric, so real and imaginary parts are contractions and $X=R+iR$. The estimates on $R$ imply those on $X$ with constants at most doubled. For type use the triangle inequality in $L^2$ for the two parts. For cotype first use the triangle inequality in $\ell_s$ for their lists of norms.

Suppose $R$ is not near Hilbert, that is, it lacks some stated exponent. By \cite[Definition 3 and Theorem 16, preprint numbering]{CC}, applied only over $\R$, there are bounded biorthogonal families $(z_{j,b},f_{j,b})$ in $R\times R^*$, $b=0,1$, with the following property. For $I_n=[2^n,2^{n+1})\cap\N$, $n\ge1$, and $t\in2^{\N}$, let
\[
 R_t=\overline{\operatorname{span}}_{\R}\{z_{j,t(n)}:j\in I_n,\ n\ge1\}.
\]
For every bounded real-linear $T:R_t\to R_u$ put
\[
 b_n(T)=2^{-n}\sum_{j\in I_n}f_{j,t(n)}(Tz_{j,t(n)}).
\]
Then $|b_n(T)-b_{n-1}(T)|\le a_n\|T\|$ for $n\ge2$, with one nonnegative summable sequence independent of $t,u,T$.

We recall the argument of \cite[Lemma 5]{CC}. For a fixed separable real space $W$, at most countably many $t$ admit maps $A_t:R_t\to W$, $B_t:W\to R_t$ with $B_t A_t=\id$. Otherwise uncountably many admit such pairs with norms bounded by a common integer $M$. Take $k$ with $M^2\sum_{n>k}a_n<1/3$. Pass to an uncountable family with common prefix through $k$. By separability of $W^{I_k}$ two distinct members $t,u$ satisfy
\[
 \max_{j\in I_k}\|A_t z_{j,t(k)}-A_u z_{j,u(k)}\|<(3M\sup_{j,b}\|f_{j,b}\|)^{-1}.
\]
For $T=B_u A_t$ this gives $|b_k(T)-1|<1/3$. At a later differing bit $m$ all functionals defining $b_m$ vanish on $R_u$. Hence $b_m(T)=0$, contradicting the tail estimate.

Take $Z_t=R_t$ over $\R$ and $Z_t=R_t+iR_t$ over $\C$. The component estimates give closedness and a real projection onto $R_t$. The spaces are infinite-dimensional by biorthogonality. In a fixed isomorphism class of $Z_t$ take $W$ to be the underlying real space of one representative. Restrict each isomorphism to $R_t$ and follow its inverse by the projection. Thus each class of parameters is countable.

Agreement after $k$ gives a common tail and complementary heads of equal dimension $\sum_{n\le k}2^n$. Indeed the coordinate functionals, extended by $f(x+iy)=f(x)+if(y)$ in the complex case, give bounded head projections. Also $t\mapsto Z_t$ is Borel. Hits of open sets can be tested on finite rational combinations of the generators, with rational real and imaginary parts over $\C$.

We detail the category step of \cite[Theorem 6]{CC}. The relation $E=\{(t,u):Z_t\simeq Z_u\}$ is the projection of a closed set in $(2^{\N})^2\times\N^{\N}$. To see this, enumerate the rational combinations by continuous functions $v_i(t)$ using the same formulas for every parameter. A witness specifies an integer $K\ge1$ and, for each $i$, a sequence of indices in the target list. Require successive terms at steps $r,r+1$ to be within $2^{-r}$. The limits $w_i$ depend continuously on these codes by the uniform tail bound. Require for every finite rational scalar list
\[
 K^{-1}\Big\|\sum c_i v_i(t)\Big\|\le\Big\|\sum c_i w_i\Big\|
 \le K\Big\|\sum c_i v_i(t)\Big\|.
\]
For each $j,r$ require a further witness index $i$ with $\|v_j(u)-w_i\|\le2^{-r}$. These are closed conditions on the codes. An isomorphism supplies witnesses by approximation. Conversely the inequalities give a well-defined rational-linear map extending by continuity to a bounded linear map bounded below. Density gives surjectivity.

For each finite witness prefix $s$ let $A_s$ be the projection with that prefix prescribed. Let $U_s$ be the union of open sets on which $A_s$ is meagre. Then $A_s\cap U_s$ is meagre by second countability. Put $V_s=(2^{\N})^2\setminus\overline{U_s}$. If $E$ is nonmeagre, $V_\varnothing$ is nonempty since the boundary of an open set is nowhere dense. In every nonempty open part of $V_s$, some $A_{s^\frown i}$ is nonmeagre since their union is $A_s$. Thus the child sets $V_{s^\frown i}$ have dense union in $V_s$. Outside the countably many nowhere dense remainders, every point of $V_\varnothing$ follows a branch. It lies in the closure of every corresponding projection. Approximate it within $2^{-n}$ by a pair with a witness extending the length-$n$ prefix. These witnesses converge to the branch. Closedness puts the point in $E$.

Hence $E$ contains an intersection of countably many dense open sets relative to some open rectangle. For each such open set and each basic open part of the second factor, project their intersection in the rectangle to the first factor. The projections are open dense. By Baire category choose a first coordinate in their intersection. Its section of $E$ contains a dense $G_\delta$ in a nonempty open part of Cantor space, contradicting countability. Thus $E$ is meagre.

Take decreasing dense open sets $D_n$ in the product with intersection disjoint from $E$. At step $n$ append one of two words of equal positive length to each previous prefix, using the same words at all nodes. Require every ordered pair of old prefixes followed by different choices to give a cylinder rectangle inside $D_n$. Each requirement is dense open on pairs of infinite continuations by prefixing and possibly interchanging factors. Meet the finitely many requirements with distinct continuations and truncate at a common sufficient length. Concatenation according to the input bits defines a continuous map $h$. It preserves eventual equality. Infinitely many differences put the output pair in every $D_n$. Thus $t\mapsto Z_{h(t)}$ witnesses ergodicity, a contradiction.
\end{proof}

\section{Two estimates on a finite array}\label{array}
By a lattice norm on scalar coordinates we mean a norm monotone under coordinatewise domination in modulus. Except for ambient axes specified below, coordinate norms are normalized on unit vectors. Fix a sufficiently large integer $d$ and put
\begin{equation}\label{parameters}
 q=d^8,\quad a=d^{-1/10},\quad b=d^{-1/40},\quad
 \theta=d^{-1/8},\quad L=d^{1/16},\quad K=d^{1/1000}.
\end{equation}
Use $q$ lattice norms $B_r$ on the same nonempty finite column set $I$. We impose one condition. For every assignment $\sigma:I\to\{1,\ldots,q\}$ there are a row $r$ and a nonzero $c\ge0$ supported on $\sigma^{-1}(r)$ with
\begin{equation}\label{dominance}
                     B_r(c)>d^{12}\max_{s\ne r} B_s(c).
\end{equation}
For example, on $\{1,\ldots,N\}^q$ take the maximum absolute sum along a line parallel to axis $r$, summing the moduli. Some color $r$ has density at least $1/q$, hence that density on some such line. Its indicator on the line has $r$-norm at least $N/q$ and all other norms one. This gives \eqref{dominance} for $N>qd^{12}$. The problem is to realize suitable norms in one space that embeds into $X$.

\subsection{Observations and retained coordinates}
Choose real unit vectors $u_1,\ldots,u_q$ in dimension $d$ such that, with $*$ denoting adjoint,
\begin{equation}\label{frame}
 \max_{r\ne s}|u_r^*u_s|\le d^{-1/3},\qquad
 q^{-1}\sum_r|u_r^*v|^4\le4d^{-2}|v|^4\quad(v\in\K^d).
\end{equation}
Take independent rows of independent signs divided by $\sqrt d$. For real weights the exponential moment of a sign sum at $t$ is at most $\exp(t^2\sum_i a_i^2/2)$ since $\cosh x\le e^{x^2/2}$. Optimizing the exponential tail bound and taking a union gives failure probability at most $2q^2\exp(-d^{1/3}/2)$ for the first assertion. Each ordered product of four unnormalized signs within a row is constant or a fair sign. All $d^4$ empirical means differ from expectation by at most $d^{-2}$ except with probability at most $2d^4\exp(-qd^{-4}/2)$. On this event of simultaneous accuracy the fourth moment differs from expectation by at most $d^{-4}(\sum|v_i|)^4\le d^{-2}|v|^4$. Pairing indices bounds the expectation by $3d^{-2}|v|^4$, also with conjugates. Both failure bounds tend to zero.

Put $B(c)^2=\sum_r B_r(c)^2$. For a column list $x=(x_t)$ write $|x|=(|x_t|)_t$. At each column let $x_t\in\K^d$, $y_t\in\K^q$ and define
\[
 h_{rt}=u_r^*x_t+y_{rt},\qquad
 N(x,y)^2=\sum_r B_r(h_r)^2+a^2B(|x|)^2+a^2b^2B(|y|)^2.
\]
Represent $(x,y)$ by the list $(h,ax,ab y)$ in an ambient lattice $V$, whose axes need not be normalized. The last two lists can each be repeated once per row. We require the following comparison on three \emph{independent} inputs $f=(f_{rt})$, $v=(v_t)$, $w=(w_t)$, of the same sizes as $h,x,y$ respectively:
\begin{equation}\label{triple}
 \begin{aligned}
 K^{-1}\mathcal N(f,v,w)&\le\|(f,v,w)\|_V\le K\mathcal N(f,v,w),\\
 \mathcal N(f,v,w)^2&=\sum_r B_r(f_r)^2+B(|v|)^2+B(|w|)^2.
 \end{aligned}
\end{equation}
The middle norm uses the actual repeated list, if applicable. The lengths in $\mathcal N$ are taken before repetition. Let $F$ be the represented subspace with the inherited norm. It is within factors $K^{\pm1}$ of $N$ and has 1-unconditional cells $F_t$ of dimension $d+q$, one per column.

\subsection{The cost of the whole space}
Let $\kappa(F)$ be the infimum of
\begin{equation}\label{cost}
        \sup_{|\lambda_{tj}|\le1}\left\|\bigoplus_{t\in I}\sum_j\lambda_{tj} A_{tj}\right\|_{F\to F}
\end{equation}
over finite lists of rank at most one on each cell with $\sum_j A_{tj}=\id_{F_t}$. Their lengths are unrestricted.

\begin{proposition}\label{large}
For all sufficiently large $d$, $\kappa(F)\ge d^{1/100}$.
\end{proposition}
\begin{proof}
Suppose a choice costs at most $d^{1/100}$. Its multipliers are bounded in $N$ by $M=K^2d^{1/100}=d^{0.012}$. First work on a single cell. We find a row that the expansion can make visible from an input perpendicular to its direction.

Suppress $t$ and write the restrictions to inputs $(v,0)$ as
\[
 A_j(v,0)=(p_j,z_j)w_j^*v,\qquad
 \sum_j p_jw_j^*=\id_d,\qquad \sum_j z_jw_j^*=0.
\]
Here $p_j,w_j\in\K^d$, $z_j\in\K^q$. Discard zero restrictions. Normalization and \eqref{frame} give
\[
 N(v,0)^2\le q(a^2+2/d)|v|^2,\qquad
 N(x,y)^2\ge qa^2(|x|^2+b^2|y|^2).
\]
Thus the Euclidean multiplier bounds on the two outputs are $2M$ and $2M/b$. For maps $s_jw_j^*:\K^d\to\K^m$ a multiplier bound $H$ implies $\sum_j |s_j||w_j|\le3H\sqrt{md}$. Indeed test between independent normalized sign vectors $e,f$ of dimensions $m,d$ and choose phases so that $\sum_j|e^*s_j||w_j^*f|\le H$. The first absolute moment of an unnormalized sign sum is at least the length of its coefficient vector divided by $\sqrt3$, by interpolation between first and fourth moments and the pairing bound. Averaging therefore gives
\begin{equation}\label{mass}
 \sum_j |p_j||w_j|\le6Md,\qquad
 \sum_j |z_j||w_j|\le6(M/b)\sqrt{qd}.
\end{equation}

Put $m_{rj}=u_r^*p_j+(z_j)_r$. Test the identity on $(u_r,0)$ in observation row $r$ and sum to obtain
\begin{equation}\label{trace}
                      q=\sum_{r,j}m_{rj}w_j^*u_r.
\end{equation}
Call a pair exceptional if $|w_j^*u_r|>L|w_j|/\sqrt d$. The fourth moment in \eqref{frame} gives, for each $j$,
\[
 \sum_{r\text{ exceptional}}|w_j^*u_r|^2\le\frac{4q|w_j|^2}{dL^2},\qquad
 \Big(\sum_r|m_{rj}|^2\Big)^{1/2}\le\sqrt{2q/d}\,|p_j|+|z_j|.
\]
By Cauchy--Schwarz and \eqref{mass} the total absolute contribution of exceptional pairs is at most
\[
 \frac{C}{L}\sum_j|w_j|\big((q/d)|p_j|+\sqrt{q/d}\,|z_j|\big)
 \le \frac{C'M}{bL}q=o(q),
\]
since $M/(bL)=d^{-0.0255}$. Constants here are absolute. This bounds even corrections concentrated on individually exceptional rows.

For each row set
\[
 D_r=\max_{v\perp u_r,\ |v|=1}\sum_j |m_{rj}|\,|w_j^*v|.
\]
Average over normalized signs in an orthonormal basis of $u_r^\perp$. The first moment bound gives $D_r\ge (3d)^{-1/2}\sum_j |m_{rj}|\,|P_{u_r^\perp}w_j|$. On nonexceptional pairs the projection length is at least $|w_j|/2$ for large $d$. Thus the remaining absolute sum in row $r$ of \eqref{trace} is at most $2\sqrt3 L D_r$. Some $D_r\ge c_1/L$ for an absolute $c_1>0$.

Make this choice in each column, giving an assignment $\sigma$. Now use \eqref{dominance} to obtain $r,c$. For each $t$ in the support take a maximizing $v_t\perp u_r$. Choose multipliers on that cell attaining the sum of magnitudes. On input $(c_tv_t,0)_t$ the observation in row $r$ vanishes and every other observation is bounded by $c$ in modulus. With $A=B_r(c)$, the squared input norm in $N$ is at most
\[
                  [qd^{-24}+a^2(1+qd^{-24})]A^2\le9a^2 A^2.
\]
The output has norm at least $c_1 A/L$ from row $r$ alone. This contradicts $3MaL=3d^{-0.0255}\to0$.
\end{proof}

\subsection{What a small subspace sees}
Consider stages $F_l$ as above on disjoint lists of coordinates in a single space $V$ with a 1-unconditional basis. Let $W$ be their closed span. The norm across stages need not be an external sum norm.

\begin{proposition}\label{small}
For $n\ge1$ and $0<\tau\le1/8$ there is a threshold $D(n,\tau)$ with the following property. Consider a finite set of stages with $d_l\ge D(n,\tau)$ and
\begin{equation}\label{sum}
                      \sum_l 10d_l^{-0.023}\le1/10.
\end{equation}
If $E$ is a subspace of their sum of dimension at most $n$, there is a linear map $J:E\to U$ with $\|J-\id_E\|_{E\to W}\le\tau$. Here $\id_E$ denotes inclusion, and $U$ is a subspace of that same sum with a 2-unconditional basis.
\end{proposition}
\begin{proof}
First we approximate the $x$ coordinates by vectors in a disjointly generated space of bounded dimension per cell. We use a coordinate version of the disjoint approximation discussed in \cite{DFKO,H}. Then we specify which observations to use as coordinates.

Let $m=\dim E>0$, the zero case being immediate. Take an Auerbach basis $e^1,\ldots,e^m$: maximize absolute determinant in the unit ball in any fixed coordinates. Replacing one column shows that each coordinate functional has norm one. Write $x^k_{it}$ for the $x$ entries of $e^k$, suppressing the stage index. Put $g_{it}=\max_k |x^k_{it}|$. Where $g_{it}>0$, approximate the tuple $(x^k_{it}/g_{it})_k$ by a point of a fixed $\delta$-net of the unit ball of $\ell_\infty^m$, with $\delta=\tau/(2m^2)$. Multiply back by $g_{it}$ and keep zero entries of $g$ zero. Extend the new lists linearly on $E$ and denote the result by $x'$.

In each cell let $R_t$ be spanned by the restrictions of $(g_{it})_i$ to the nonempty classes of equal net point, ignoring zeros. These generators are disjoint and $x'_t(E)\subset R_t$. Enlarge $R_t$ by the vectors $x_t^k$ to a space $V_t$. Its dimension is at most some $H=H(n,\tau)$ by the sizes of the nets for $m\le n$.

Call a row active in this cell if $|P_{V_t}u_r|>\theta$ and denote the active set by $A_t$. For large enough $d$ depending only on $H$,
\begin{equation}\label{active}
 \sum_{r\in A_t}|u_r^*v|^2\le2|v|^2\quad(v\in\K^d),\qquad
 |u_r^*v|\le\theta|v|\quad(r\notin A_t,\ v\in V_t).
\end{equation}
Indeed any list of at most $\lceil3H/\theta^2\rceil$ rows has Gram norm at most two. Its maximum absolute row sum is at most $1+\lceil3H d^{1/4}\rceil d^{-1/3}$ by \eqref{frame}. If that many rows were active their squared projections would sum to more than $3H$, but testing on an orthonormal basis of $V_t$ gives at most $2H$. This proves \eqref{active}.

Put $s_{rt}=y_{rt}+u_r^*x_t$ on active rows and $s_{rt}=y_{rt}$ elsewhere. On $x_t\in V_t$ and arbitrary $s_t$ compare two maps into $V$:
\[
 P(x,s)=(h,ax,ab y),\qquad P_0(x,s)=(s,ax,ab s),
\]
with the stated repetitions and $y$ recovered from $s,x$. The observation error is at most $\theta |x_t|$ per entry. The error on retained $y$ has length at most $\sqrt2 ab|x_t|$ before repetition. By \eqref{triple} the error on a stage costs at most $K(\theta+\sqrt2 ab)B(|x|)$, whereas $P_0$ there has norm at least $K^{-1}aB(|x|)$. The error is therefore at most $3d_l^{-0.023}$ times the comparison norm. Contractive stage projections, the triangle inequality and \eqref{sum} give
\begin{equation}\label{perturb}
                 \|(P-P_0)(x,s)\|\le(1/10)\|P_0(x,s)\|.
\end{equation}
On $x_t\in R_t$ the disjoint generators and separate $s$ coordinates have pairwise disjoint images under $P_0$. Their images under $P$ thus form a basis of constant at most $1.1/0.9<2$ for a subspace $U$ of the actual sum.

On $E$ keep $s$ fixed and replace $x$ by $x'$ under $P$ to obtain $J$. For $\|e\|\le1$ the error under $P_0$ has only retained $x$ entries, bounded by $m\delta\sum_k a|x^k_{it}|$ in modulus. Each retained list of $e^k$ has norm at most one by suppression, including repetitions. Thus the error is at most $m^2\delta$ globally. Since $x'-x$ lies cellwise in $V_t$, \eqref{perturb} bounds the actual error by $1.1m^2\delta<\tau$.
\end{proof}

\section{Coding eventual equality}\label{coding}
We first give the estimates that allow an isomorphism to mix all coordinates. We use the lattice arguments of Hamad \cite[Section 3]{H}. We give the marginal bound in second mean and apply the diagonal compression separately to the two terms of a factorization.

\subsection{Two sign estimates}
In a space with a 1-unconditional basis and finite cotype $s$, disjoint vectors satisfy
\begin{equation}\label{disjoint}
           \Big(\sum_i\|v_i\|^s\Big)^{1/s}\le C_s\Big\|\sum_i v_i\Big\|
\end{equation}
by sign invariance. For a random coordinate set $A$ with marginal probabilities at most $\rho$ and $w\ge0$,
\[
                    \E\|w\mathbf1_A\|\le C\rho^{1/s}\|w\|.
\]
For $0<\rho\le1/2$ take $k=\lfloor1/\rho\rfloor$ independent samples and delete from each the coordinates seen earlier. Conditionally on each original sample every entry survives with probability at least $(1-\rho)^{k-1}\ge1/4$. Jensen's inequality bounds each expected disjoint part below by a quarter of the original expectation. Their sum costs at most $C_s k^{1-1/s}\|w\|$ by H\"older and \eqref{disjoint}. Other values of $\rho$ are immediate.

Since the restricted norm is at most $\|w\|$, its $L^2$ norm costs at most $C'\rho^{1/(2s)}\|w\|$. Consequently
\begin{equation}\label{marg}
 \big(\E\|(w_i\xi_i)_i\|^2\big)^{1/2}\le C''\|w\|\sup_i(\E|\xi_i|^{4s})^{1/(4s)}.
\end{equation}
Normalize the supremum to one. The part below one costs at most $\|w\|$. On layers $2^j\le|\xi_i|<2^{j+1}$, Markov's inequality gives marginal bound $2^{-4sj}$, hence a summable cost $C'2^{1-j}\|w\|$. No independence is required.

For two independent sign families we obtain
\begin{equation}\label{alpha}
 \E\Big\|\sum_{t,j}\eps_t\delta_j c_{tj}v_{tj}\Big\|
 \le C_\alpha\E\Big\|\sum_{t,j}\eps_t\delta_j v_{tj}\Big\|\qquad(|c_{tj}|\le1).
\end{equation}
At each coordinate the scalar $L^{4s}$ norm on the left is bounded by a constant times the square function $(\sum_{t,j}|v_{tj}|^2)^{1/2}$ there. Apply the sign moment estimate twice, using Minkowski in $L^{2s}$ for the intermediate sum of squares. The scalar estimate follows by integrating the sign tail bound used for \eqref{frame}, separately on real and imaginary parts. On the right the square function is the exact scalar $L^2$ norm, hence bounded by a constant times the first moment by interpolation with the fourth moment. Divide by the square function, setting zero quotients to zero. Apply \eqref{marg} on the left and Jensen's inequality on the right. Coordinate truncations give the result for arbitrary finite arrays of vectors. In particular the $L^2$ mean norm of a single sign sum is equivalent to the norm of its lattice square function. Inequality \eqref{alpha} passes to subspaces and through isomorphisms.

\begin{lemma}\label{factor}
Suppose $\id_F=S_1T_1+S_2T_2$ through spaces $U_1,U_2$ respectively. If $\dim U_1=m$ and $U_2$ has a finite 2-unconditional basis and satisfies \eqref{alpha}, then
\[
 \kappa(F)\le m\|S_1\|\|T_1\|+4 C_\alpha\|S_2\|\|T_2\|.
\]
\end{lemma}
\begin{proof}
Write $P_t$ for the cell projections. Insert rank-one coordinate projections $Q_j$ from an Auerbach basis of $U_1$ and the given basis of $U_2$. Compress the resulting lists to each cell. They sum to the cell identities. For each $A=S_1Q_jT_1$ the diagonal compression is contractive since
\[
 \sum_tP_t A P_t=\E\Big(\sum_t\eps_t P_t\Big)A\Big(\sum_t\eps_t P_t\Big).
\]
Left multiplication by $\sum_t c_{tj}P_t$ costs at most one. Sum over $m$ coordinates.

For the second product apply \eqref{alpha} to $v_{tj}=Q_j T_2P_t x$. The expectation on the right is at most $2\|T_2\|\|x\|$. Apply $(\sum_t\eps_t P_t) S_2(\sum_j\delta_j Q_j)$ to the left-hand sum and average. The result is $\sum_{t,j}c_{tj}P_tS_2Q_jT_2P_t x$, giving the stated bound.
\end{proof}

\begin{proposition}\label{code}
Let $X$ have a 1-unconditional basis and finite cotype, and contain a copy of its square. Suppose one can construct successive disjoint stages of Section~\ref{array} in one ambient space with a 1-unconditional basis. Allow an arbitrary lower bound on $d$ at each stage depending on all previous choices. If the resulting closed span $W$ of the represented spaces embeds into $X$, then $X$ is ergodic.
\end{proposition}
\begin{proof}
Choose the stages successively, writing $m_l=\dim F_l$, so that
\begin{align*}
 d_l^{1/100}&\ge l\Big(1+\sum_{i<l}m_i\Big),\qquad 10d_l^{-0.023}\le 2^{-l}/10,\\
 d_l&\ge D(m_i,1/(8i))\qquad(i<l).
\end{align*}
Use sufficiently large $d_l$ for Proposition~\ref{large}. In a separate copy of $X$ choose successive basis intervals $H_l$ of dimensions $m_l$. Work in $W\oplus_\infty X$, which embeds into $X$ and hence satisfies \eqref{alpha} with a fixed constant. For each sequence take the closed span of $F_l$ at ones and $H_l$ at zeros. Compose with the embedding. The map is Borel by testing hits on finite rational combinations of selected generators as in Lemma~\ref{type}. Finite changes replace equal-dimensional complemented heads and preserve isomorphism.

Suppose two sequences differ infinitely often but the spaces before embedding are isomorphic by $T$ of distortion $C$. After interchanging them if necessary, a source $F_l$ is absent in the target for infinitely many $l$. Restrict $T$ to such an $F_l$. Put $S=P_{F_l}T^{-1}$, using the source projection. Truncate the intermediate target to finitely many stages including the first $l$, with product error below $1/8$. This follows by uniform convergence of contractive truncations on compact sets.

Let $R_1,R_2,R_3$ be the contractive projections onto the selected stages before $l$, the retained $H$ stages at or after $l$, and the retained $F$ stages after $l$, respectively. The image $R_3T(F_l)$ has dimension at most $m_l$. By Proposition~\ref{small} its inclusion is approximated within $1/(8l)$ by a map $J$ into a subspace of those same stages with a 2-unconditional basis. That subspace and $\ran R_2$ form a maximum sum, with a 2-unconditional basis and the same bound in \eqref{alpha}.

For $l>C$ the operator $D=S(R_1T+R_2T+JR_3T)|_{F_l}$ differs from the identity by less than $1/8+C/(8l)<1/4$. Factor $\id_{F_l}=D^{-1}D$ through the head and the indicated maximum sum. The outgoing maps $R_1T$ and $R_2T+JR_3T$ cost at most $2\|T\|$ each. The return maps are restrictions of $D^{-1}S$ of norm at most $2\|T^{-1}\|$. With $h=\sum_{i<l}m_i$, Lemma~\ref{factor} gives
\[
       l(1+h)\le d_l^{1/100}\le\kappa(F_l)\le4C(h+4C_\alpha).
\]
This fails for arbitrarily large such $l$. The map is a reduction.
\end{proof}

\section{Making disjoint copies}\label{copies}
It remains to construct the stages in Proposition~\ref{code} for the space $X$ of Section~\ref{reduction}. We shall use the following consequence of Lemma~\ref{type}. For each $\zeta>0$ and disjoint vectors $z_1,\ldots,z_m$ in $X$,
\begin{equation}\label{power}
 C_\zeta^{-1}m^{-\zeta}\Big(\sum_i\|z_i\|^2\Big)^{1/2}
 \le\Big\|\sum_i z_i\Big\|
 \le C_\zeta m^\zeta\Big(\sum_i\|z_i\|^2\Big)^{1/2}.
\end{equation}
Take $1/p-1/2,1/2-1/s<\zeta$ and use sign invariance. For arbitrary vectors the same bounds, with a change of constant, hold with the lattice square function norm in the middle by Section~\ref{coding}. Both statements apply also in the coordinates of a normalized disjoint block sequence.

\subsection{One spacing rule for arbitrarily many copies}
In the finite-power argument of \cite[Section 1]{H} partition the basis instead into countably many sets, giving arbitrarily late intervals of increasing distances to each set. Uniform minimality supplies embeddings $T_j:X\to X$ into these disjoint coordinate spaces with lower bound one and upper bound $C$ independent of $j$.

Each functional tends uniformly to zero on tail unit balls. Otherwise finite truncation and rotation give successive unit blocks on which it takes real values bounded below by a positive constant. Their first $m$ terms have sum norm bounded below by a multiple of $m$, contradicting type $p>1$ and unconditionality.

For each $k$ choose increasing $h(k)$ such that on the first $k$ coordinates the tails of $T_j$ after $h(k)$ have operator norm below $2^{-k-5}$ for $j\le k$. This follows by compactness. Choose strictly increasing $f(k)>k$ so that on the tail after $f(k)$ the first $h(k)$ coordinates of $T_j$ have norm below $2^{-k-5}$ for $j\le k+1$. Use the preceding functional estimate on finitely many coordinates.

Call a sequence of normalized finite blocks $v_i$ spaced if
\[
       \min\supp v_{i+1}>f(k_i),\qquad k_i=\max\supp v_i.
\]
For $j\le i$ truncate $T_jv_i$ to $(h(k_{i-1}),h(k_i)]$, starting at zero for $i=1$. The resulting $v_{ji}$ are disjoint over all pairs. For fixed $j$ the errors sum to at most $2\sum_{k\ge1}2^{-k-5}=1/16$, since $k_i\ge i$. Each coefficient is bounded by the original sum norm. Thus
\begin{equation}\label{copiesbound}
 \tfrac12\Big\|\sum_{i\ge j} c_i v_i\Big\|
 \le\Big\|\sum_{i\ge j}c_i v_{ji}\Big\|
 \le (C+1)\Big\|\sum_{i\ge j}c_i v_i\Big\|.
\end{equation}

If every infinite spaced sequence has Hilbertian span, there are a cutoff $N$ and a common Euclidean equivalence constant for all finite spaced sequences past $N$. Otherwise concatenate sequences with unbounded constants, placing each past the required gap. A normalized unconditional sequence in a Hilbertian space is Euclidean by averaging squared Hilbert norms over signs. This contradicts the concatenation. In this \emph{separated case}, spaces supported on successive intervals past $N$ with these gaps have sum norm equivalent to the Hilbert sum of their norms. Test one normalized vector per occupied interval. Skipping intervals preserves spacing since $f$ is increasing.

Otherwise fix a spaced sequence with non-Hilbertian closed span $Y$. Use its vectors as coordinates on $Y$. Consider the following comparison, motivated by \cite[Lemma 3.2]{H}. For a fixed $Q\ge2$, ask whether there are a tail and a constant $D_*$ with this property. Take any finite array of finitely supported unit vectors $\xi_{rt}$ in that tail with $Q$ rows. Require disjoint supports between distinct columns, allowing overlaps within a column. In each column interchange row one with a row of choice, possibly itself. Some list of these swaps must give
\begin{equation}\label{swap}
 \Big\|\sum_t c_t\xi'_{1t}\Big\|\le D_*\max_{2\le r\le Q}\Big\|\sum_t c_t\xi'_{rt}\Big\|
 \quad\text{for all scalars }(c_t).
\end{equation}
If this holds, entries with norms in $[a',b']$, $a'>0$, cost at most an extra factor $b'/a'$ by normalization and disjoint column multipliers. We do not assume any bound on dimensions in unconditional decompositions to obtain \eqref{swap}. We use its failure as a construction.

\subsection{When no row count works}
At each stage take $q=d^8$ and choose a unit array failing \eqref{swap} with $Q=q$ and constant $qd^{12}$ arbitrarily far in the tail. Set $B_r(c)=\|\sum_t c_t\xi_{rt}\|$. These are normalized lattice norms. If an assignment had no witness in \eqref{dominance}, on each group assigned to $r$ we would have $B_r\le d^{12}\max_{s\ne r} B_s$ by taking moduli. Swap row $r$ into first place on that group. The other rows undergo a fixed relabelling there. Bound each restricted norm by the corresponding full new row norm and sum over at most $q$ groups. This contradicts failure of \eqref{swap}.

We must make the rows independent even if their original vectors overlap. Use $M=q(1+d+q)$ copy indices in \eqref{copiesbound}, one per pair $(r,k)$ with $0\le k\le d+q$. Require the original indices in $Y$ to be at least $M$ and beyond those used earlier. Replace the basis in $\xi_{rt}$ by its $(r,k)$ copy to get $\xi_{rt}^{[r,k]}$. These vectors are disjoint over all triples $(r,k,t)$ and all stages. Within a copy use disjointness of the columns. Across stages even reused copy indices act on disjoint ranges of $i$. Give the closed span of these axes the norm inherited from $X$.

Represent the independent inputs of \eqref{triple} by
\[
 \sum_{r,t}\left(f_{rt}\xi_{rt}^{[r,0]}+\sum_{i=1}^d v_{it}\xi_{rt}^{[r,i]}
                +\sum_{j=1}^q w_{jt}\xi_{rt}^{[r,d+j]}\right).
\]
The last two lists repeat for every $r$. A single unit entry in a retained list has reference norm $\sqrt q$, not one. Apply \eqref{power} to the $M$ copy sums and then \eqref{copiesbound} within each copy. In each original row the square function of the $d$ lists with coefficients $v_{it}$ has norm exactly $B_r(|v|)$ by disjointness of columns. The $q$ lists with coefficients $w_{jt}$ give $B_r(|w|)$. Using the square function version of \eqref{power} and combining in Euclidean norm costs in total at most
\[
                  C'_\zeta M^\zeta q^\zeta\le C''_\zeta d^{24\zeta}.
\]
At $\zeta=10^{-5}$ this is eventually below $K=d^{1/1000}$. This proves \eqref{triple} in one ambient lattice contained in $X$. Proposition~\ref{code} gives the contradiction.

\section{Building the rows on a product}\label{product}
Two cases remain. In the separated case put $Y=X$. In the comparison case retain $Y$ and fix a row count $Q$ for which \eqref{swap} holds. In either case we first find small families far from Euclidean space. Their size bound must precede any restriction on the size of their coordinates.

\begin{lemma}\label{families}
For every $R>1$ there is an integer $P(R)$ such that in any tail of $Y$, for any $\delta>0$, there are at most $P(R)$ disjoint positive normalized finite vectors with coordinates at most $\delta$ whose span has $d_2>R$.
\end{lemma}
\begin{proof}
We use the diffuse family and rounding arguments of Hamad \cite[Section 5]{H}. Hamad credits Dilworth, Ferenczi, Kutzarova and Odell \cite{DFKO} for disjoint approximation. They in turn cite Johnson for the dimension bound. We give the rounding argument explicitly to keep the bound independent of the coordinate threshold used in Lemma~\ref{amplify}.

Choose $m$ so large that every sum of $m$ distinct basis vectors normalized to norm one has coordinates at most $\delta$, by \eqref{disjoint}. Some infinite disjoint sequence of such normalized sums in the given tail has non-Hilbertian span. Otherwise concatenation gives a uniform Euclidean equivalence on a further tail, also for the unnormalized sums since their norms lie in $[1,m]$.

Indeed, that equivalence would make the tail Hilbertian. Group the decreasing magnitudes of any finitely supported tail vector into $m$-tuples, padding with zeros on unused axes. Write $b,c$ for the lists of maxima and minima. By monotonicity the norm lies between $\max(b_1,C_m^{-1}|c|)$ and $C_m|b|$. These bound it above and below by fixed multiples of $|b|$ since $b_{i+1}\le c_i$. The Euclidean norm lies between $|b|$ and $\sqrt m |b|$, giving the contradiction.

In the non-Hilbertian disjoint span thus obtained, suppression bounds all coordinates of every unit vector by $\delta$ in modulus. Independently of $m$ fix an $n$-dimensional $G\subset Y$ with $d_2(G)>4CR$, where $C$ is a uniform minimality constant for $Y$. Embed into the disjoint span and truncate on finitely many generators with additional distortion at most two by compactness. The image $E$ has $d_2(E)>2R$. Take an Auerbach basis $e^1,\ldots,e^n$. In coordinates of the disjoint generators put $g_i=\max_k|e_i^k|$, so $\|g\|\le n$. For $g_i>0$ round $(e_i^k/g_i)_k$ to a fixed $(4n^2)^{-1}$-net of the sup norm unit sphere, then multiply back. Each basis vector moves by at most $1/(4n)$, so the linear change differs from inclusion by at most $1/4$. Its distortion is below two. The image lies in the span of restrictions of $g$ to the nonempty net classes. Normalize these restrictions. They are positive and disjoint in the original basis, with coordinates at most $\delta$. Their span has distance greater than $R$ and the net size $P(R)$ is independent of $\delta$ and the tail.
\end{proof}

\subsection{Euclidean coordinates on each vector}
For a finite or infinite list of disjoint positive normalized finitely supported $w_i\in Y$ and positive integers $m_i$, let $\mathcal B$ be the completion of the finite sums under
\begin{equation}\label{enlarge}
        \|z\|_{\mathcal B}=\Big\|\sum_i |z_i|w_i\Big\|_Y,\qquad z_i\in\K^{m_i}.
\end{equation}
Its scalar coordinates are 1-unconditional. The following lemma lets us use this norm on all stages at once. We prove it in Section~\ref{gauss}.

\begin{lemma}\label{amplify}
If \eqref{swap} holds for $Q$ rows, there are a tail, $A>1$ and $\rho>0$ such that $\mathcal B$ embeds in $Y^{Q-1}$ provided the $w_i$ lie in that tail and
\begin{equation}\label{flat}
              \sum_i\big(Q^i+A^{m_1+\cdots+m_i}\big)\sqrt{\|w_i\|_\infty}<\rho.
\end{equation}
Without \eqref{swap}, for a finite list with given upper bounds on its length and dimensions, $\mathcal B$ embeds in $Y$ if the coordinates of the $w_i$ are sufficiently small in terms of these bounds and $Y$. This embedding uses only their supports and has distortion bounded solely in terms of $Y$.
\end{lemma}

\subsection{Two slice tests}
Take $R=d^{40}$ and $2q$ successive families from Lemma~\ref{families}. For each family the ratio of the maximum to minimum of its coordinate norm on the Euclidean sphere exceeds $R$, by testing the coordinate identity. By the pigeonhole principle and unconditionality choose $q$ families with norms $E_r$ on $I_r$ and nonnegative Euclidean unit vectors $c^r$ such that
\[
       \text{all } E_r(c^r)>d^{20}\qquad\text{or all } E_r(c^r)<d^{-20}.
\]
Use $I=\prod_{r=1}^q I_r$ and set
\[
 B_r(z)=E_r\left(\left(\Big(\sum_{t:\,t_r=i}|z_t|^2\Big)^{1/2}\right)_{i\in I_r}\right).
\]
These are normalized lattice norms. We adapt the line and plane tests of \cite[Section 6]{H} to an arbitrary assignment of columns.

In the large case take a positive norming functional $f^r$ for $c^r$ in $E_r$ by replacing coefficients by moduli. Use the product of the probabilities $\pi_i^r=c_i^r f_i^r/E_r(c^r)$. Some row $r$ receives mass at least $1/q$. Fix all indices except $t_r$ so the assigned set on that line has conditional mass at least $1/q$. Restrict $c^r$ there to that set, extending by zero. Pairing with $f^r$ gives $B_r$ greater than $d^{20}/q=d^{12}$. Each other norm is at most one since it uses only one outer coordinate.

In the small case use probabilities $\pi_i^r=(c_i^r)^2$. Choose $r$ as before but now fix $t_r$ to a positive-mass value leaving conditional assigned mass at least $1/q$. Restrict $\prod_{s\ne r}c^s_{t_s}$ to that assigned set on the slice. Its $B_r$ norm is at least $q^{-1/2}=d^{-4}$. Each other norm is at most $E_s(c^s)<d^{-20}$ by dropping the restriction and summing the remaining squares. Both tests give \eqref{dominance}.

\subsection{Storing the lists and choosing the thresholds}
In \eqref{enlarge} give family member $w_{ri}$ a Euclidean block of dimension
\[
                         (1+d+q)\prod_{s\ne r}|I_s|.
\]
Store in it $(f_{rt},v_t,w_t)$ for every column with $t_r=i$, repeating the last two inputs for every $r$. Here $w_t$ denotes the third input of \eqref{triple}, not the family member. The contribution from row $r$ alone has norm
\[
 B_r\big((|f_{rt}|^2+|v_t|^2+|w_t|^2)^{1/2}_{t\in I}\big).
\]
This lies between the maximum and the sum of the three separate norms $B_r(f_r),B_r(|v|),B_r(|w|)$. It therefore compares with their Euclidean aggregate within $\sqrt3$. Across rows the disjoint estimate \eqref{power} costs $C_\zeta q^\zeta$. Again $\zeta=10^{-5}$ proves \eqref{triple} for large $d$. The unconditional basis used in Proposition~\ref{small} is in the domain lattice. Its images need not be disjoint.

At each stage choose $d$ first, subject to the past-dependent bounds of Proposition~\ref{code}. Before selecting any family we have upper bounds
\[
                 2qP(R)\quad\text{and}\quad(1+d+q)P(R)^{q-1}
\]
on the number of new vectors and the individual dimensions. In the comparison case enumerate the retained vectors in order of construction. All earlier counts and dimensions are known. Hence even the exponential factors in \eqref{flat} have advance bounds independent of the required flatness. Choose $\delta$ so the new terms at stage $l$ contribute less than $2^{-l-1}\rho$ with these upper bounds. Choose the families successively in the specified tail beyond all earlier supports. The entire lattice embeds into $Y^{Q-1}$, hence into $X$.

In the separated case use the finite assertion of Lemma~\ref{amplify} with the same advance bounds. Start every stage strictly beyond the cutoff $N$ of Section~\ref{copies} and, after the first, strictly beyond $f$ at the last coordinate of the preceding interval. Use the external Hilbert sum of the stage lattices. The support-preserving embeddings rescaled to lower bound one have a common upper bound. The separated estimate embeds their sum into $X$. Thus Proposition~\ref{code} applies in both cases once we prove the lemma.

\section{Simultaneous Euclidean enlargement}\label{gauss}
We prove Lemma~\ref{amplify}. Hamad's argument \cite[Section 4]{H} removes swaps that can depend on the whole Gaussian sample. We use the same estimate a second time to handle all directions in finite nets. The cost grows exponentially with the preceding dimensions, which is why the order of choices in Section~\ref{product} matters.

\subsection{A bound for all prefixes}
Work first with real coordinates, also in the complex case. For a finite list put $D(c)=\|\sum_i c_i w_i\|$ and $\ell_i=\sqrt{\|w_i\|_\infty}$. For any dual unit vector $f$ the list $(f(j)w_i(j))_j$ has sum of moduli at most one by unconditionality and supremum at most $\ell_i^2$ by normalization. Thus the diagonal map $x\mapsto xw_i$ from Euclidean space into $Y$ has norm at most $\ell_i$. A coordinate multiplier $g$ of independent standard real Gaussians satisfies
\begin{equation}\label{mean}
            c_0\|w\|\le\E\|gw\|\le C_0\|w\|,
\end{equation}
with $c_0=\E|g_1|$, $C_0\ge1$, by Jensen on magnitudes and \eqref{marg}.

Suppose \eqref{swap} holds with $Q$ rows. Fix the tail and comparison constant $D_*\ge1$ for entries of norms in $[c_0/2,2C_0]$. Take independent standard Gaussian vectors $g_{ri}$ on $\supp w_i$. Write $R_r c=\sum_i c_i g_{ri}w_i$ and
\[
 Z(g)=\sup_{D(c)\le1}\left(\|R_1 c\|-D_*\max_{2\le r\le Q}\|R_r c\|\right).
\]
This is nonnegative and Lipschitz in column $i$ with constant $L_i=(1+D_*)\ell_i$ since $|c_i|\le1$.

Suppose that for each $i$ we have $b_i$ deterministic ways to obtain a standard Gaussian column from random data local to that column, independently between columns. For fixed choices $u$ the resulting list $g^u$ has the original joint law. We claim
\begin{equation}\label{prefix}
          \E\max_u |Z(g^u)-\E Z|\le 2\sum_i L_i\prod_{j\le i} b_j.
\end{equation}
Integrate $Z$ over independent columns after $i$ to form $Z_i$, with $Z_0=\E Z$. For a fixed choice prefix subtract $Z_{i-1}$ on its shorter prefix from $Z_i$ on the prefix. Conditionally on earlier local data the latter function of a standard Gaussian column is $L_i$-Lipschitz and has mean the former. Thus the mean absolute difference is at most $2L_i$ by \eqref{dev}. Sum over the prefixes of length $i$ to bound their maximum. Telescope and sum over $i$. No choice must be made before the later columns are seen.

First use \eqref{prefix} for the $Q$ swaps in each column. Replace each entry $g_{ri}w_i$ of norm outside the prescribed interval by $w_i$. Its expected replacement cost, zero if unchanged, is at most $C\ell_i$. Indeed on the exceptional event the deviation of the norm from its mean is at least $c_0/2$ by \eqref{mean}. The cost is at most this deviation plus $C_0+1$, so use \eqref{dev}. Comparison gives a list of swaps with $Z$ zero for the modified entries. For that list on the original entries $Z$ is at most $1+D_*$ times the sum of replacement costs. Taking the minimum over swap lists and using \eqref{prefix} gives
\begin{equation}\label{swaperror}
                        \E Z\le C_1\sum_i Q^i\ell_i.
\end{equation}

\subsection{Directions chosen after the sample}
One fixed direction per column is not enough. Even a single Gaussian functional on a plane has a unit kernel vector depending on the sample. Take finite $\eta$-nets $N_i$ of the real Euclidean unit spheres of dimensions $m_i-1$, of size at most $(1+2/\eta)^{m_i}$. This bound follows by comparing disjoint balls of radius $\eta/2$ in a maximal separated set with the ball of radius $1+\eta/2$.

At each coordinate $j\in\supp w_i$ and row $r$ use an independent standard Gaussian vector $G_{rij}\in\R^{m_i}$. For $u_i\in N_i$ put $g^u_{ri}(j)=\langle G_{rij},u_i\rangle$. Apply \eqref{prefix} with $b_i=|N_i|$ and use \eqref{swaperror}. For $Z^*=\max_u Z(g^u)$ this gives
\begin{equation}\label{uniform}
 \E Z^*\le C_2\sum_i\left(Q^i+(1+2/\eta)^{m_1+\cdots+m_i}\right)\ell_i.
\end{equation}
The constant is independent of $\eta$ and the dimensions. Impose that the sum on the right before multiplication by $C_2$ be less than $\rho=c_0/(2C_2)$.

Write $A_r z$ for the vector with entries $w_i(j)\langle G_{rij},z_i\rangle$ on the corresponding supports and zero elsewhere. Test on $z_i=c_i u_i$, $D(c)=1$. For each fixed test point $\E\|A_r z\|\in[c_0,C_0]$ by disjoint supports and \eqref{mean}. Let $k=Q-1$. Integrate the defining inequality with error $Z^*$ over all but the first row. For each fixed first row this bounds the supremum of $\|A_1 z\|$ on the test set by $D_* k C_0$ plus the conditional mean of $Z^*$. Integrating instead over the first row gives simultaneously on the test set
\[
 c_0\le D_*\max_{r>1}\|A_r z\|+\E[Z^*\mid (G_{rij})_{r>1}].
\]
Both statements follow by integration with the other entries held fixed. The extrema are measurable by compactness and continuity.

Take the operator $T$ of the last $k$ rows with maximum norm in the target. Write $U,V$ for the supremum and infimum of $\|Tz\|$ on the test set. Summing the individual supremum bounds for the upper estimate, we get
\[
 \E U\le B=k(D_* k C_0+c_0/2),\qquad \E V\ge b=c_0/(2D_*).
\]
Since these constants do not depend on $\eta$, fix $0<\eta\le1/2$ so that $2\eta B<b/2$ and set $A=1+2/\eta$ in \eqref{flat}. Every unit vector of \eqref{enlarge} is within $\eta$ of a test point by preserving its block lengths. Thus $\|T\|\le2U$ and the lower bound on the full sphere is at least $V-2\eta U$. The expectation of
\[
                  V-2\eta U-\frac{b}{8B}\|T\|
\]
is positive. Some realization therefore has distortion at most $8B/b$. Rescale to lower bound one. The same constants work on every prefix. For an infinite list pass to a diagonal subsequence of the rescaled maps on increasing prefixes. Each basis image stays bounded in a fixed finite-dimensional support in the $k$ copies. Both bounds pass to finite sums and then to the completion.

\subsection{A single finite list and complex scalars}
Without comparison use one row. For a fixed unit vector of \eqref{enlarge} the expected image norm lies in $[c_0,C_0]$. The Gaussian Lipschitz constant is at most $\sum_i\ell_i$, by the diagonal estimate and $|z_i|\le1$. Fix $0<\eta<1/2$ with $4C_0\eta<c_0/4$. Cover the entire unit sphere by an $\eta$-net of size at most $(1+2/\eta)^{\sum_i m_i}$ by the same volume argument in the domain norm. By \eqref{dev}, Markov's inequality and a union bound, some realization has norms between $c_0/2$ and $2C_0$ on the net if $\sum_i\ell_i$ is sufficiently small in terms of the dimension bound. Its operator norm is at most $4C_0$ and lower bound at least $c_0/4$. The map uses only the specified supports.

Over $\C$ extend the real maps complex linearly. In both domain and target the norm is between the maximum and sum of the norms of the two parts. The upper bound at most doubles and the lower bound decreases by at most a factor two. Supports are unchanged. This proves Lemma~\ref{amplify}.

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
Section~\ref{copies} gave the reduction when comparison fails for every row count. In the two remaining cases Lemma~\ref{amplify} supplies the joint embeddings required at the end of Section~\ref{product}. Proposition~\ref{code} again gives ergodicity. A fixed embedding into the original space takes closed subspaces to closed subspaces and pulls a hit of an open set back to a hit of its open inverse image. It preserves and reflects isomorphism. This contradicts the initial assumption in all cases.
\end{proof}

\section*{Acknowledgments}
This work was produced with material assistance from Beyond, a research system operated by Nth Research Collective. Beyond assisted with the literature search, the development and checking of the proofs, and the text. The author accepts full responsibility for all mathematical claims and proofs. This preprint has not been peer reviewed.

\end{document}